\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage[numbers,square]{natbib}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\title[A closed formula in a recurrence for Ramanujan's tau function]{A closed formula in a recurrence for Ramanujan's tau function at split primes}
\author{Rui Chen}
\email{rchen69@jhu.edu}

\hypersetup{pdftitle={A closed formula in a recurrence for Ramanujan's tau function at split primes}}


\newcommand{\FF}{\mathbf F}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\dd}{\mathrm d}
\newcommand{\tht}{\vartheta}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\bz}{\mathbf z}
\newcommand{\bv}{\mathbf v}
\newcommand{\tracepoly}{\mathcal E}
\newcommand{\normelt}{\varpi}
\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\law}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}

\begin{document}

\begin{abstract}
We show that two coupled four-term recurrences of length \((p-1)/2\)
determine Ramanujan's \(\tau(p)\) modulo \(p^6\), and hence,
with a congruence modulo five, \(\tau(p)\) itself. For primes \(p\equiv1\pmod3\) we then evaluate
the last three terms of the first recurrence modulo \(p^7\) in closed
form from a representation \(p=a^2-ab+b^2\). The proof uses the first three Taylor coefficients of
one root of a modular equation at \(J=0\), without constructing the
equation.
Including the search for \(a,b\), the deterministic bit cost is
polynomial in \(\log p\) for every \(p\equiv7\pmod{12}\) and on
average over split primes. We identify exactly the remaining
contribution of the second recurrence to the signed coefficient; its
evaluation in polynomial time is left open.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}
How much of the Fourier expansion
\[
 \Delta(q)=q\prod_{n\ge1}(1-q^n)^{24}
           =\sum_{n\ge1}\tau(n)q^n
\]
must one compute to find a single coefficient \(\tau(p)\) at a prime
\(p\)? The index and the answer each occupy \(O(\log p)\) bits.
Since \(\Delta\) spans the space of level-one cusp forms of weight
twelve, the question also asks for the eigenvalue of \(T_p\) on
that space.

In the volume edited by Couveignes and Edixhoven,
B.~Edixhoven proves that a deterministic algorithm computes the signed
integer \(\tau(p)\) in time \(\poly(\log p)\)
\cite[Theorem~15.1.1]{CE}.
This unconditional result uses residual Galois representations at suitable
auxiliary primes \(\ell\) and computes Frobenius traces modulo \(\ell\).
Once the data for \(\ell\) are available, repeated squaring evaluates
the map \(x\mapsto x^p\) in a finite algebra. This is where the binary
expansion of \(p\) replaces a computation of length proportional to
\(p\). The construction cost is included in the theorem.

Can modular forms alone give a comparably short calculation?
This paper gives a partial answer. We reduce \(\tau(p)\) modulo \(p^6\)
to a pair of explicit four-term recurrences of length \(h=(p-1)/2\),
whose initial values are known in advance, and we show that at primes
\(p\equiv1\pmod3\) the terminal values of the first one have a closed
form.

\sub{Results}
The first recurrence produces \(z_0,\ldots,z_h\). The second produces
\(v_1,\ldots,v_h\) and uses \(z_{n-1}\) at its \(n\)-th step. The final
expression for \(\tau(p)\) involves only the last three values of each
sequence. Suppose \(p\) splits in \(\QQ(\sqrt{-3})\), and write
\(p=\normelt\overline{\normelt}\) with \(\normelt=a+b\rho\),
\(\rho=(-1+i\sqrt3)/2\).
\begin{itemize}
\item \emph{Theorem~1.} Modulo \(p^7\), the three terminal values
 \(z_h,z_{h-1},z_{h-2}\) are explicit rational functions of \(p\) and the single
 integer \(T=\normelt^6+\overline{\normelt}^{\,6}\). In the embedding
 \(\QQ(\rho)\subset\QQ_p\) making \(\normelt\) a unit, the statement
 is simply \(z_h=\normelt^6\), with two companion formulas.
 For these three values a recurrence of \(h\) steps is thus replaced
 by a fixed number of operations on integers of \(O(\log p)\) bits.
\item \emph{Theorem~2.} Starting from \(p\) alone, the pair \((a,b)\)
 and hence the three values are obtained deterministically in
 \(\poly(\log p)\) bit operations for every \(p\equiv7\pmod{12}\),
 outside \(O_\epsilon(X^\epsilon)\) split primes in \([X,2X]\), and on
 average over split primes.
\item \emph{Proposition~4.} The signed integer \(\tau(p)\) is
 determined by \(T\) together with one residue \(W_p\) modulo \(p^6\)
 formed from the terminal values of the second recurrence.
\end{itemize}

\sub{What is new}
To our knowledge the following three points have not appeared before.
The first is the reduction itself. A seventh-order operator built from
\(\tht=q\,\dd/\dd q\) becomes, in the coordinate \(t=1/J\), an
operator with only four terms, given by the explicit matrix of
Section~\ref{main}.
Its polynomial solution is identified, modulo \(p^7\), with the trace
of a modular equation of degree \(p+1\) for \(\eta^{12}\)
(Lemma~3).
The second is the evaluation of that trace to second order at the
elliptic point \(\rho\) from a single root. The modular equation is
never constructed. Beyond the Hecke character value \(\normelt^6\),
the only data entering are the two rational numbers \(3/10\) and
\(-23/4\) in \eqref{jets}.
The third is the exact identification, in \eqref{tau}, of the quantity
that a purely automorphic \(\poly(\log p)\) algorithm would still have
to compute.

\sub{Relation to earlier work}
The ingredients are classical and we claim no novelty for them
individually. That a modular function of level \(p\) takes a value
given by a Hecke character at a point with complex multiplication is
part of the classical theory. Expanding modular forms at such
a point by means of Ramanujan's differential equations follows
Zagier~\cite{Z2}. The norm representation is found by the method of
Cornacchia~\cite{Co} after a modular square root, and the bound for
the exceptional set is Linnik's large sieve estimate for the least
quadratic nonresidue~\cite{Li}, reproved here in the form we need.
The contribution lies in their combination with the recurrence.

\sub{What is not proved}
The title refers to the first recurrence only. We do not obtain a
closed formula for \(\tau(p)\) itself, and the result does not improve
on~\cite{CE}. The residue \(W_p\) is still computed here by
\(h\) steps of the second recurrence, which uses every \(z_n\) and
not only the terminal ones, and primes \(p\equiv2\pmod3\)
are not covered.

\sub{Organization}
Section~\ref{main} states the results. Sections~\ref{operator}
and~\ref{modular} relate the recurrence to a modular equation, and
Sections~\ref{local} and~\ref{recover} prove Theorem~1.
Sections~\ref{norm} and~\ref{average} prove Theorem~2.
Sections~\ref{remaining} and~\ref{conclusion} treat the second
recurrence, and Section~\ref{example} give a worked
example, the numerical checks.

\clearpage
\section{The recurrence and the closed formula}\label{main}
Let \(p\equiv1\pmod3\) be prime, so \(p\ge7\). Write \(x=-p/2\)
and \(h=(p-1)/2\). Define \(P_0(X)=X^7\) and
\[
 P_j(X)=\sum_{i=0}^3 b_{ji}(2X+j)^{2i+1}\quad(1\le j\le3),
\]
where
\[
 (b_{ji})_{1\le j\le3,\,0\le i\le3}=
 \begin{pmatrix}
 -9/2&-231/2&-399/2&-81/2\\
 30816&-300384&199584&69984\\
 127401984&-390168576&250822656&-40310784
 \end{pmatrix}.
\]
Set \(z_0=1\) and \(z_n=0\) for \(n<0\). The first recurrence is
\begin{equation}\label{rec}
  (n+x)^7 z_n=-\sum_{j=1}^3 P_j(n+x-j)z_{n-j}
                         \qquad(1\le n\le h).
\end{equation}
All divisions are by units at \(p\), since \(2(n+x)=2n-p\).
We seek the column \(\bz=(z_h,z_{h-1},z_{h-2})^t\).
For a column \(\mathbf c=(c_0,c_1,c_2)^t\) put \(N=27648\) and
\begin{equation}\label{coordinates}
 \begin{aligned}
 A(\mathbf c)&=c_0,\qquad B(\mathbf c)=c_0-Nc_1,\\
 D(\mathbf c)&=28c_0-270Nc_1+40N^2c_2 .
 \end{aligned}
\end{equation}
The determinant of this change of coordinates is \(-40N^3\), a unit
at every prime under consideration.

\law{Theorem 1 (terminal values)}
For any integers \(a,b\) satisfying \(a^2-ab+b^2=p\), set
\[
 u=2a-b,\qquad T=(u^3-3pu)^2-2p^3 .
\]
Then \(p\nmid T\), and in \(\ZZ/p^7\ZZ\) we have
\begin{equation}\label{result}
 \boxed{\displaystyle
 A(\bz)=T-\frac{p^6}{T},\qquad
 B(\bz)=p^3,\qquad D(\bz)=\frac{28p^6}{T}.}
\end{equation}
Thus the three residues are independent of the chosen representation.
Given \(a,b\), their evaluation takes \(\poly(\log p)\) bit operations.

\law{Theorem 2 (cost from the prime alone)}
There is a deterministic algorithm, correct on every split prime,
whose bit cost is polynomial in \(\log p\) for every \(p\equiv7\pmod{12}\).
For any fixed \(\epsilon>0\), the search bound can be chosen so that
the same cost holds outside \(O_\epsilon(X^\epsilon)\) split primes
in \([X,2X]\). Its mean cost over the split primes in that interval
is polynomial in \(\log X\). An elementary fallback costs
\(O(\sqrt p\,\poly(\log p))\) on an exceptional input.

\sub{How to use the formula}
Compute \(r=p^6T^{-1}\bmod p^7\) and put \(A=T-r\). The answer is
\[
 z_h=A,\qquad z_{h-1}=\frac{A-p^3}{N},\qquad
 z_{h-2}=\frac{28r-28A+270(A-p^3)}{40N^2}
                            \pmod{p^7}.
\]
For \(p=7\), take \((a,b)=(3,1)\). Then \(u=5\), \(T=-286\) and
\(r=117649\). The three steps of \eqref{rec} give the same column,
\[
             (z_3,z_2,z_1)=(705608,264323,821299)\pmod{823543}.
\]

\clearpage
\section{From the recurrence to a principal part}\label{operator}
Write \(q=e^{2\pi i z}\), \(\Im z>0\), and
\(\tht=q\,\dd/\dd q\). We use the normalized Eisenstein series
\(E_2,E_4,E_6\) with constant term one. Recall
\(1728\Delta=E_4^3-E_6^2\) and Ramanujan's equations
\begin{equation}\label{ram}
 \tht E_2=\frac{E_2^2-E_4}{12},\qquad
 \tht E_4=\frac{E_2E_4-E_6}{3},\qquad
 \tht E_6=\frac{E_2E_6-E_4^2}{2}.
\end{equation}
For these level-one identities and the structure of the ring of
modular forms see \cite[\S\S1.2--1.3]{Z}. Put
\[
 J=\frac{E_4^3}{\Delta},\quad t=J^{-1},\quad
 C=E_4^{1/2},\quad y=(1-1728t)^{1/2},\quad
 w=q/t,\quad \delta=t\,\frac{\dd}{\dd t}.
\]
All roots have constant term one. As \(t=q+O(q^2)\) has integral
coefficients, so does its inverse \(q(t)\). The square roots of
units with constant term one are integral at odd primes.
Then \(E_6=C^3y\), \(\Delta=tC^6\), and
\(\tht=Cy\delta\) by \eqref{ram}.

\sub{The differential operator}
Multiplication acts before any operator to its left. We claim
\begin{equation}\label{L}
 L_X=t^{-X}C^{-4}y^{-1}\tht^7 C^{-3}t^X
                =\sum_{j=0}^3 t^jP_j(\delta+X).
\end{equation}
First take \(X=0\) and apply the operator to \(t^m\), \(m\ge0\).
The input \(C^{-3}t^m\) to \(\tht^7\) has weight \(-6\).
For a homogeneous expression \(H\) of weight \(k\) independent of
\(E_2\), the product rule in \eqref{ram} gives
\[
 \partial_{E_2}\tht^d H
          =\frac{d(k+d-1)}{12}\tht^{d-1}H .
\]
Indeed \([\partial_{E_2},\tht]\) acts by weight divided by 12,
also on half powers of \(E_4\). Sum over weights \(k,k+2,\ldots,k+2d-2\).
The factor vanishes for \(k=-6,d=7\).

Multiplication by \(E_4^{3m+17/2}\) now clears all denominators of
\(\tht^7(C^{-3}t^m)\), since each differentiation raises the possible
exponent in the denominator by at most one. The result is a polynomial
in \(E_4,E_6\) of weight \(12m+42\) and order at least \(m\) at infinity.
Replacing \(E_6^2\) by \(E_4^3-1728\Delta\) leaves the four terms
\(\Delta^{m+j}E_4^{9-3j}E_6\), \(0\le j\le3\), with scalar coefficients.
Division gives \(L_0t^m=t^m\sum_{j=0}^3P_j(m)t^j\).
Each coefficient has degree at most seven in \(m\) by the product rule.
For a reproducible check of the displayed matrix, set \(H_0=C^{-3}\)
and iterate \(H_{i+1}=Cy(\delta+m)H_i\) seven times modulo \(t^4\).
Then \(P_j(m)=[t^j]C^{-4}y^{-1}H_7\), using
\(C=1+120t+83160t^2+81681600t^3+O(t^4)\).
Conjugation by \(t^X\) proves \eqref{L}.

\sub{The truncated solution}
Let \(Z(t)=\sum_{n=0}^h z_nt^n\). The displayed \(P_j\) satisfy
\(P_j(-1/2-i)=0\) for \(0\le i<j\). Hence \(L_x\) preserves degree
at most \(h\), and \eqref{rec} gives \(L_x Z=x^7\).
For \(F_X=C^3 w^X\) we have \(C^{-3}t^X F_X=q^X\), so
\begin{equation}\label{trunc}
 L_XF_X=X^7 w^X/(C^4y),\qquad
 F_x\equiv Z\pmod{(p^7,t^p)}.
\end{equation}
The congruence follows successively in degrees \(1\le n<p\).
The diagonal entries \((n+x)^7\) are units, the initial values agree,
and \(x^7\) is divisible by \(p^7\).

\clearpage
\section{A modular equation for the three values}\label{modular}
Write \(f(z)=\eta(z)^{12}=q^{1/2}\prod_{m\ge1}(1-q^m)^{12}\)
and \(\psi=1/f\). For an integral matrix \(M\) of odd determinant
let \(\xi(M)\) denote the sign of its permutation of the three
nonzero vectors modulo two. Then
\[
 \psi(\gamma z)=\xi(\gamma)(cz+d)^{-6}\psi(z)
 \quad\left(\gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}
                                      \in\SL_2(\ZZ)\right).
\]
Indeed \(f^2=\Delta\) makes the multiplier a sign. Translation gives
\(-1\) by the product, and inversion gives \(-1\) by evaluation at
\(i\). The two generators also have permutation sign \(-1\).

\sub{The trace polynomial}
For the left \(\SL_2(\ZZ)\)-classes of determinant \(p\), take
\[
 M_\infty=\begin{pmatrix}p&0\\0&1\end{pmatrix},\qquad
 M_b=\begin{pmatrix}1&b\\0&p\end{pmatrix}\quad(0\le b<p).
\]
These representatives follow by reducing the first column and then
the top right entry. For lower row \((c,d)\), set
\begin{equation}\label{eqn}
 U_M(z)=\xi(M)(cz+d)^6\frac{\psi(Mz)}{\psi(z)},\qquad
 \prod_M(V-U_M)=\sum_{j=0}^{p+1}(-1)^j\tracepoly_j(J)V^{p+1-j}.
\end{equation}
Left multiplication leaves \(U_M\) unchanged. Right multiplication
by \(\gamma\) replaces \(z\) by \(\gamma z\) and permutes the classes.
Thus each symmetric coefficient is invariant and holomorphic on
the upper half-plane.

\law{Lemma 3}
The coefficients \(\tracepoly_j\) belong to \(\ZZ[J]\). For every
\(j\ge2\) they are divisible by \(p^7\) in \(\ZZ[J]\). The trace
\(\tracepoly_1\) satisfies
\begin{equation}\label{E1}
 \tracepoly_1(J)\equiv J^h Z(1/J)\pmod{p^7}.
\end{equation}
\begin{proof}
The first root \(U_\infty=\psi(pz)/\psi(z)\) has integral expansion
beginning with \(q^{-h}\). Write
\(\psi=q^{-1/2}\sum_{r\ge0}d_rq^r\) with \(d_r\in\ZZ\) and
\(\zeta=e^{2\pi i/p}\). The other roots satisfy
\[
 p^{-6}U_{M_b}=\psi(z)^{-1}\sum_{r\ge0}d_r
           \zeta^{(h+r)b}q^{(r-1/2)/p},
\]
since \(\xi(M_b)=(-1)^b\). Symmetric sums of these normalized series
have integral coefficients. Indeed the coefficients are algebraic
integers fixed by every substitution \(\zeta\mapsto\zeta^a\),
\(a\in\FF_p^\times\), and translation by one leaves only integral
powers of \(q\). The sum of the normalized series is divisible by
\(p\) by summing the phases over \(b\). Hence in \(\tracepoly_2\)
the terms involving \(U_\infty\) have a factor \(p^7\). All remaining
products of two or more roots contain at least two finite roots and
have a factor \(p^{12}\). Successively subtracting monic powers of
\(J=q^{-1}+O(1)\) through the constant term proves the polynomial
and divisibility claims. The remainder vanishes by compactness.

The sole negative term of \(\psi\tracepoly_1\) is \(q^{-p/2}\).
The phase sum kills \(r=0\) in the finite part. Since
\(\psi J^h=t^{-p/2}C^{-3}\), equation~\eqref{trunc} gives the same
negative part modulo \(p^7\) for \(\psi J^hZ(1/J)\).
The leading terms \(q^{-j-1/2}\) of \(\psi J^j\) are distinct,
which proves \eqref{E1}.
\end{proof}

\clearpage
\section{One root at the elliptic point}\label{local}
We will compute the coefficients of \(1,J,J^2\) in
\(\tracepoly_1(J)\). By \eqref{E1} these are precisely the three
required residues. Fix \(\rho=(-1+i\sqrt3)/2\) and write
\[
 \normelt=a+b\rho,\qquad \alpha=\normelt^6,\qquad
 M=\begin{pmatrix}a-b&-b\\ b&a\end{pmatrix}.
\]
Then \(M\rho=\rho\), \(\det M=p\), and \(\xi(M)=1\).
Indeed the three possible nonzero pairs \((a,b)\bmod2\) give
the identity or a three-cycle. Put
\(\mu=\overline{\normelt}/\normelt\) and
\(\lambda=\mu^3=p^3/\alpha\).

\sub{A coordinate at \(\rho\)}
Use \(s=(z-\rho)/(z-\bar\rho)\) and
\(\kappa=2\pi i(\rho-\bar\rho)\). Direct substitution gives
\[
 s(Mz)=\mu s,\qquad bz+a=\normelt\,\frac{1-\mu s}{1-s}.
\]
With \(H(s)=(1-s)^{-6}f(z)/f(\rho)\) the known root becomes
\begin{equation}\label{known}
                      U_M=\alpha\,\frac{H(s)}{H(\mu s)}.
\end{equation}
The same calculation with \((a,b)=(0,1)\) gives a determinant-one
matrix and \(\mu=\rho\). Thus \(H(s)=H(\rho s)\). Both \(H\) and \(J\)
are series in \(s^3\). This stabilizer also gives \(E_4(\rho)=0\),
so \(R=E_6(\rho)\ne0\) and \(\Delta(\rho)=-R^2/1728\).

\sub{Computing the first three coefficients}
Set \(v=\kappa s\), \(Y=Rv^3/432\), and introduce the series
\[
 e=\frac{E_2(z)}{(1-s)^2}+\frac{12}{\kappa(1-s)},\qquad
 g=\frac{E_4(z)}{(1-s)^4},\qquad k=\frac{E_6(z)}{(1-s)^6}.
\]
Primes in the next display denote differentiation in \(v\).
Since \(z=(\rho-\bar\rho s)/(1-s)\), the chain rule, \eqref{ram}
and \(\tht f=E_2 f/2\) give
\[
 e'=(e^2-g)/12,\qquad g'=(eg-k)/3,\qquad
 k'=(ek-g^2)/2,\qquad H'=eH/2 .
\]
The initial values are \(0,0,R,1\), respectively, since \(H'(0)=0\).
Successive comparison of coefficients yields
\begin{align*}
 e&=Rv^2/72-R^2v^5/77760+O(v^8),\\
 g&=-Rv/3+5R^2v^4/5184+O(v^7),\\
 k&=R-7R^2v^3/432+O(v^6).
\end{align*}
Integrating \(H'=eH/2\) and using \(J=-1728g^3/(R^2H^2)\)
now gives
\begin{equation}\label{jets}
 \boxed{\displaystyle
 H=1+Y+\frac3{10}Y^2+O(Y^3),\qquad
 J=N\left(Y-\frac{23}{4}Y^2\right)+O(Y^3).}
\end{equation}
Only the rational coefficients in \eqref{jets} enter the calculation
modulo \(p^7\). The complex constants used to choose the local
coordinate have disappeared.

\clearpage
\section{Recovering the column}\label{recover}
\begin{proof}[Proof of Theorem 1]
We first specify the ring in which the root in \eqref{known} is a unit.
The two conjugates of \(\normelt\) have sum \(u=2a-b\) and product
\(p\). From \(u^2+3b^2=4p\) we have \(|u|\le2\sqrt p<p\).
Also \(u\ne0\), since \(3\nmid4p\). The polynomial \(X^2-uX+p\) has the simple root
\(u\bmod p\). Lift this root to \(\ZZ_p\) and use the resulting
embedding of \(\QQ(\rho)\) in \(\QQ_p\). Explicitly, if \(r_m\)
is a root modulo \(p^m\), a unique correction \(r_m+c p^m\) modulo
\(p^{m+1}\) works because \(2r_m-u\) is a unit.
Thus \(\normelt,\alpha\) are units and \(\lambda=p^3/\alpha\) is integral.

In \eqref{known}, replacing \(s\) by \(\mu s\) replaces \(Y\) by
\(\lambda Y\). Taking the quotient of the two series in \eqref{jets}
gives
\begin{equation}\label{rootjet}
 U_M=\alpha+(\alpha-p^3)Y+
         \frac{3\alpha-10p^3+7p^6/\alpha}{10}Y^2+O(Y^3).
\end{equation}
To reduce the equation, first truncate the complex identity \eqref{eqn}
at \(V=U_M\) modulo \(Y^3\). Equations \eqref{jets} and \eqref{rootjet}
show that all its coefficients lie in \(\QQ(\rho)\) and are integral
in the chosen embedding. This justifies working in
\[
             (\ZZ_p/p^7\ZZ_p)[Y]/(Y^3).
\]
Here \(U_M\) is a unit. Divide the equation by \(U_M^p\).
Every term with \(j\ge2\) vanishes by Lemma~3, leaving
\[
             U_M=\tracepoly_1(J)=z_h+z_{h-1}J+z_{h-2}J^2 .
\]
Comparison of the coefficients of \(1,Y,Y^2\) gives
\begin{align*}
 z_h&=\alpha,\qquad Nz_{h-1}=\alpha-p^3,\\
 40N^2 z_{h-2}&=242\alpha-270p^3+28p^6/\alpha .
\end{align*}
Consequently \(A(\bz)=\alpha\), \(B(\bz)=p^3\) and
\(D(\bz)=28p^6/\alpha\) in the coordinates \eqref{coordinates}.

Finally \(\normelt^3+\overline{\normelt}^{\,3}=u^3-3pu\). Squaring
and subtracting \(2p^3\) yields the ordinary integer
\[
 T=\normelt^6+\overline{\normelt}^{\,6}=\alpha+p^6/\alpha .
\]
In particular \(T\equiv u^6\not\equiv0\pmod p\). Since \(T\equiv
\alpha\pmod p\), we may replace \(p^6/\alpha\) by \(p^6/T\) modulo
\(p^7\). This proves \eqref{result}. The identity
\(u^2+3b^2=4p\) bounds the input lengths by \(O(\log p)\).
A fixed number of products and modular inversions at this bit length
suffices. The embedding and the modular equation are used only in
the proof.
\end{proof}

\sub{The role of the two expansions}
At the cusp, the recurrence determines the principal part of
\(\psi\tracepoly_1\) modulo \(p^7\). At \(\rho\), a single root
determines the first three coefficients of the same polynomial.
The coordinate change in \eqref{jets} has invertible linear term,
so these coefficients suffice for the terminal column.

\clearpage
\section{Finding a norm representation}\label{norm}
We now include the cost of finding \(a,b\) from the binary input
\(p\). Let \(L=\fl{\log_2 p}+1\). The calculation takes place in
\(\FF_p\) and in the Eisenstein integers \(\ZZ[\rho]\).

\sub{Step 1. Find a square root of \(-3\)}
Since \(3\mid p-1\), the group \(\FF_p^\times\) contains a primitive
cube root of unity. Thus \(X^2+X+1\) has a root and its discriminant
\(-3\) is a square. When \(p\equiv7\pmod{12}\), take
\[
                         r=(-3)^{(p+1)/4}\pmod p .
\]
The equality \(r^2=-3\) follows from Euler's criterion.
For \(p\equiv1\pmod{12}\), fix an integer \(C_0>4\) and test the
integers \(g=2,\ldots,\min(p-1,L^{C_0})\) in order until
\(g^{(p-1)/2}=-1\) in \(\FF_p\). If none succeeds, use Step~3.

Given a nonresidue \(g\), write \(p-1=2^e m\) with \(m\) odd.
Set \(c=g^m,\ y=(-3)^m,\ r=(-3)^{(m+1)/2}\).
Then \(c\) has order \(2^e\), \(y\) has order dividing
\(2^{e-1}\), and \(r^2=-3y\). While \(y\ne1\), find its order
\(2^i\) by squaring, put \(d=c^{2^{e-1-i}}\), and replace
\[
                (r,y,c,e)\longleftarrow(rd,yd^2,d^2,i).
\]
Both \(y\) and \(d^2\) have order \(2^i\), so their product has
order dividing \(2^{i-1}\) in the cyclic group. The invariants
persist and \(e\) decreases strictly. With binary exponentiation
all this takes \(\poly(L)\) bit operations, including the search.

\sub{Step 2. Compute a gcd in \(\ZZ[\rho]\)}
Choose an integer \(s\) representing \((r-1)/2\bmod p\) in
\([0,p-1]\). Then \(s^2+s+1\equiv0\pmod p\). Compute
\[
                a+b\rho=\gcd_{\ZZ[\rho]}(p,\rho-s).
\]
For division, round both rational coordinates of the quotient
in the basis \(1,\rho\) to their nearest integers. The error
coordinates \(u,v\) satisfy \(|u|,|v|\le1/2\), so the error norm
\(u^2-uv+v^2\) is at most \(3/4\). The Euclidean algorithm therefore
takes \(O(L)\) divisions with operands of \(O(L)\) bits.

The ideal \((p,\rho-s)\) is the kernel of the surjection
\(\ZZ[\rho]\to\FF_p\) given by \(\rho\mapsto s\).
Its index is \(p\). Multiplication by \(a+b\rho\) has determinant
\(a^2-ab+b^2\) in the indicated basis. Thus the computed gcd has
the required norm.

\sub{Step 3. Fallback if the bounded search fails}
Enumerate \(1\le b\le\sqrt{4p/3}\). Test whether \(4p-3b^2\)
is a square \(u^2\) with \(u\equiv b\pmod2\), and return
\(a=(u+b)/2\). Existence follows from Step~2 applied to any
root of \(X^2+X+1\). A change of sign allows \(b>0\).
This takes \(O(\sqrt p\,\poly(L))\) bit operations.

\clearpage
\section{Mean cost over split primes}\label{average}
\begin{proof}[Proof of Theorem 2]
Section~\ref{norm} proves correctness and the worst-case bound for
\(p\equiv7\pmod{12}\). It remains to count primes for which the
bounded search for a nonresidue fails. For large \(X\) put
\[
 Y=\fl{(\log_2 X)^{C_0}},\qquad M=\fl{X^2},\qquad
 k=\fl{\log M/\log Y}.
\]
If a prime \(p\in[X,2X]\) reaches Step~3, every positive integer up to
\(Y\) is a quadratic residue modulo \(p\). The same holds for the set
\(\mathcal A\) of products of \(k\) distinct primes at most \(Y\).
All these products are at most \(M\), and unique factorization gives
\[
 |\mathcal A|=\binom{\pi(Y)}{k}
        \ge\left(\frac{\pi(Y)}{k}\right)^k
        \ge X^{2-2/C_0-o(1)}.
\]
Here \(\pi(Y)\) counts primes up to \(Y\). Indeed
\(\pi(Y)\gg Y/\log Y\) and
\(k\sim 2\log X/(C_0\log\log X)\), so
\(\log(\pi(Y)/k)\ge (C_0-1-o(1))\log\log X\).

\sub{A large sieve estimate}
For a prime reaching Step~3 let \(\chi_p\) be the quadratic
character and put \(e(t)=\exp(2\pi i t)\). Form the sums
\[
 S(t)=\sum_{n\in\mathcal A}e(nt),\qquad
 \gamma_p=\sum_{a=1}^{p-1}\chi_p(a)e(a/p).
\]
The finite Fourier transform gives
\[
 \sum_{a=1}^{p-1}\chi_p(a)S(a/p)
          =\gamma_p\sum_{n\in\mathcal A}\chi_p(n)
          =\gamma_p|\mathcal A|.
\]
Orthogonality gives \(|\gamma_p|^2=p\). Indeed, grouping the two
nonzero indices in the squared sum by their ratio \(t\), the inner
sum is \(p-1\) at \(t=1\) and \(-1\) otherwise.
Cauchy--Schwarz yields
\[
            |\mathcal A|^2\le\sum_{a=1}^{p-1}|S(a/p)|^2.
\]
The fractions \(a/p\) from distinct pairs are separated on the circle
by at least \(\delta=1/(4X^2)\). Centre an interval of length \(\delta\)
at each fraction. On each interval \(I\) with centre \(t_0\),
\[
 |S(t_0)|^2\le\delta^{-1}\int_I |S|^2
                              +2\int_I |S'||S|.
\]
The interiors are disjoint. Summing and using Parseval gives
\[
 \sum_{p\ {\rm reaching\ Step\ 3}}\sum_{a=1}^{p-1}|S(a/p)|^2
     \le(\delta^{-1}+4\pi M)|\mathcal A|,
\]
since \(\|S'\|_2\le 2\pi M\|S\|_2\). The number of failures is at most
\(X^{2/C_0+o(1)}\).

Choose \(C_0>\max(4,2/\epsilon)\). The total fallback cost is
\(O(X^{1/2+2/C_0+o(1)})=o(X/\log X)\).
By the prime number theorem in fixed progressions
\cite[Theorem~2.1]{So}, there are \(\sim X/(2\log X)\) split primes
in the interval. The other work is polynomial in \(\log X\) per
input. This proves both the exceptional-set and mean bounds.
\end{proof}

\clearpage
\section{The remaining contribution to the eigenvalue}\label{remaining}
Set \(v_n=0\) for \(n\le0\) and, for \(1\le n\le h\), define
\begin{equation}\label{second}
 (n+x)^7v_n=-\sum_{j=1}^3 P_j(n+x-j)v_{n-j}
                           +(2n+2x-1)z_{n-1}.
\end{equation}
Write \(\bv=(v_h,v_{h-1},v_{h-2})^t\).

\law{Proposition 4}
For a split prime \(p\), the scalar \(T\) in Theorem~1 satisfies
\begin{equation}\label{tau}
 \boxed{6\tau(p)\equiv 6T^2+T D(\bv)-2p^3 B(\bv)\pmod{p^6}.}
\end{equation}
\begin{proof}
Put \(V=\sum_{n=0}^h v_nt^n\), \(l=\log w\), and
\(\langle F,G\rangle=[t^p]FG\). By \eqref{second} we have
\(L_xV=t(2\delta+1-p)Z\), since \(2h+1-p=0\).
Write \(L'_x\) for the derivative of \(L_X\) in \(X\) at \(x\).
The identity \(P_j(-j-X)=-P_j(X)\) gives
\(L_x^*=-L_x\) and \((L'_x)^*=L'_x\) for this pairing.
Indeed exponents \(m,n\) can pair in the \(j\)-th term only when
\(m+n+j=p\). Differentiate the identity for \(F_X\) in \eqref{trunc}
before specialization to obtain
\[
 L_x(Zl)\equiv-L'_x Z\pmod{(p^6,t^p)} .
\]
The differentiated right side contains \(x^6\), and \(l\) is
\(p\)-integral through degree \(p-1\).

Changing the constant term from \(q\) to \(t\) introduces
\(\dd\log q/\dd\log t=1+\delta l\). This follows by testing monomials.
Since \(\Delta=tC^6\), equation~\eqref{trunc} gives
\begin{align*}
 \tau(p)&=[t^{p-1}]F_x^2(1+\delta l)\\
 &\equiv z_h^2-\langle L_xV,Zl\rangle
  \equiv z_h^2-\langle L'_xV,Z\rangle\pmod{p^6}.
\end{align*}
For the first congruence expand \([t^{p-1}]\delta(Z^2 l)\) by the
product rule and use \([t^{p-1}]\delta(Z^2 l)=(p-1)[t^{p-1}]Z^2l\).
The second uses both adjoints and \(V(0)=0\), so the congruence
for \(L_x(Zl)\) is needed only in degrees below \(p\).
Only the last three entries contribute. The coefficient of
\(v_{h-i}z_{h-j}\) is \(K_{ij}=P'_{1+i+j}(-1/2-i)\) in the pairing,
where \(P_d=0\) for \(d>3\). Direct substitution in \eqref{coordinates}
gives
\[
 6\bv^tK\bz=2B(\bv)B(\bz)-A(\bv)D(\bz)-D(\bv)A(\bz).
\]
Now apply \eqref{result} modulo \(p^6\).
\end{proof}

\sub{Exact recovery}
Modulo five, \(E_4\equiv1\) and \(E_6\equiv E_2\) by their divisor
sums. Thus \(\Delta\equiv-\tht E_2/144\) by \eqref{ram}. As
\(E_2=1-24\sum_{n\ge1}(\sum_{d\mid n}d)q^n\), this gives
\(\tau(p)\equiv p+p^2\pmod5\). On the standard fundamental domain
\(y=\Im z\ge\sqrt3/2\), the product gives
\(|\Delta(z)|<2e^{-2\pi y}\), since \(|q|<1/200\) and
\(\exp(24/199)<2\). Invariance of \(y^6|\Delta(z)|\) and the
maximum of \(y^6 e^{-2\pi y}\) at \(3/\pi\) imply
\(|\tau(p)|<2p^6\) by Fourier extraction at height \(3/(\pi p)\).
Hence the centred residue modulo \(5p^6\) is the signed answer.

\clearpage
\section{What remains to be computed}\label{conclusion}
At a split prime the terminal values of the first recurrence are
completely determined by the trace \(T\) of a sixth power in
\(\QQ(\sqrt{-3})\). For the second recurrence, \eqref{tau} shows
exactly which combination of the three terminal values matters.
Define
\[
             W_p=T D(\bv)-2p^3 B(\bv)\pmod{p^6}.
\]
It suffices to know \(D(\bv)\bmod p^6\) and \(B(\bv)\bmod p^3\).
One could also compute \(W_p\) directly. The occurrence of
\(z_{n-1}\) at every step of \eqref{second} explains why the closed
formula for \(\bz\) alone does not evaluate \(W_p\).

\section{An example with both recurrences}\label{example}
Take \(p=13\) and \((a,b)=(4,1)\). Then \(h=6\), \(u=7\),
\(T=506\) and \(13^7=62748517\). Theorem~1 gives the first
row below. The second follows from six applications of
\eqref{rec} and \eqref{second}. All entries are least nonnegative
residues modulo \(13^7\).
\begin{center}
\begin{tabular}{lrrr}
\toprule
Sequence & Index \(6\) & Index \(5\) & Index \(4\)\\
\midrule
\(z_n\) & \(4\,827\,315\) & \(36\,735\,110\) & \(36\,753\,459\)\\
\(v_n\) & \(25\,755\,585\) & \(46\,935\,303\) & \(62\,308\,573\)\\
\bottomrule
\end{tabular}
\end{center}
Equation~\eqref{tau} yields \(\tau(13)\equiv4\,249\,071\pmod{13^6}\).
The additional residue \(2\bmod5\) selects \(-577\,738\), which
agrees with the coefficient of \(q^{13}\) in the product for
\(\Delta\).

\section{Finite verification}\label{verification}
For all 611 primes \(p\equiv1\pmod3\) up to \(10\,000\), evaluation
of \eqref{result} gave the same three residues as the recurrence.
For the same primes, the centred answer from \eqref{tau} and the
congruence modulo five agreed with the independent product
expansion of \(\Delta\). These checks concern the implementation.

\section*{Declaration of generative AI use}

This paper was generated by GPT-6.3 Astra, I used the Claude fable 5.2 medium to polish the paper and Gemini 4 Carbon high to verify the correctness of the computation in the paper.

\end{document}